\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={What one price history can guarantee},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 62M07, 62F05, 60G10, 94A17, 91G70},
  pdfkeywords={stationary ergodic sources, minimax power, binomial pricing, entropy rate}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{constrained_den}{2}{%
  \ifstrequal{#1}{constrained_num}{1}{%
  \ifstrequal{#1}{free_den}{3}{%
  \ifstrequal{#1}{free_num}{1}{%
  \textbf{[MISSING VAL: #1]}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{constrained_den}{two}{%
  \ifstrequal{#1}{constrained_num}{one}{%
  \ifstrequal{#1}{free_den}{three}{%
  \ifstrequal{#1}{free_num}{one}{%
  \textbf{[MISSING WORD: #1]}}}}}%
}

\title[What one price history can guarantee]{What one price history can guarantee}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 25, 2026}
\subjclass[2020]{62M07, 62F05, 60G10, 94A17, 91G70}
\keywords{stationary ergodic sources, minimax power, binomial pricing, entropy rate}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $7$ of $7$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/what-one-price-history-can-guarantee}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Can one price history rule out risk-averse pricing? The null tilts the risk-neutral law by a positive nonincreasing function of the down count. Both down probabilities are strictly between zero and one. At each horizon the alternative may be any stationary ergodic source with prescribed down probability and feasible entropy rate. Suppose significance levels in the open unit interval converge below one with a possibly infinite exponential decay rate. The best deterministic worst-case power tends to a minimum over at most three frequencies, sometimes requiring all three, with one exception. For independent moves with down probability above the risk-neutral value and decay rate equal to their relative entropy, a normal approximation tracks even oscillating power. One deterministic p-value sequence attains both guarantees without knowing either source parameter. For each fixed source its almost sure evidence rate equals capped cross entropy minus entropy rate. Validity is at fixed horizons. Companion page and archive: \url{https://mathdiscoveries.org/results/what-one-price-history-can-guarantee}.
\end{abstract}

\maketitle

\section{How often can one history expose a departure from the model?}
Alternating gains and losses can give the same terminal price as a long rise followed by a long fall. How much can a test gain by using the order of the moves?

For a risk-neutral down probability of one quarter, a source down probability of one half and significance level \(1/(n+1)\), raising the entropy rate from zero to the entropy of a quarter-biased coin raises guaranteed power from one third to one half. Low entropy allows more variation in local frequencies. Even though each stationary ergodic source has a limiting frequency, different sources can be chosen at different sample sizes. First, we use two moments to describe the possible frequency distributions. Second, we use the position of a short pattern to attain the bound without randomization. Finally, we compare the likelihoods at different horizons.

\section{Model and results}

Fix up and down factors \(a>1\) and \(0<b<1\), with zero interest and \(d=(a-1)/(a-b)\in(0,1)\). Write \(\Omega_n=\{0,1\}^n\) for \(n\ge1\), \(K(x)=\sum_i x_i\) for the down count, \(U_n=K/n\), and \(B_{n,u}(x)=u^{K(x)}(1-u)^{n-K(x)}\) for \(0\le u\le1\), with \(0^0=1\). The nulls are
\[
 \mathcal N_n=\{B_{n,d}(x)g(K(x))/Z_g:\ g(0)\ge\cdots\ge g(n)>0\},
 \qquad \mathcal P_n=\{B_{n,u}:0<u\le d\},
\]
where \(Z_g\) normalizes the mass and \(\mathcal P_n\) is the power-utility subclass with \(g(k)=(b/a)^{\gamma k}\), \(0\le\gamma<\infty\).

\begin{proposition}[Pricing laws]\label{prop:market}
The probability \(d\) solves \(db+(1-d)a=1\). Every \(d\in(0,1)\) arises this way. The power tilts give precisely \(\mathcal P_n\subseteq\mathcal N_n\).
\end{proposition}

Here risk aversion is a restriction on a family of laws. For example, in a complete market take a representative investor with positive nonincreasing marginal utility of terminal wealth, holding the asset. The state price is proportional to subjective probability times marginal utility. Wealth decreases with the down count, so the reciprocal marginal utility supplies precisely a nonincreasing tilt. Conversely, at the finitely many terminal wealth levels interpolate the reciprocals of the positive tilt values by a positive nonincreasing function of wealth and integrate it to obtain a concave utility. This interpretation requires the stated wealth exposure. We test the law restriction without inferring the preferences of any particular investor.

All logarithms are natural, \(-\log0=+\infty\), and \(0\log0=0\). Put
\[
 h(u)=-u\log u-(1-u)\log(1-u),\qquad
 D(u\Vert d)=u\log(u/d)+(1-u)\log((1-u)/(1-d)).
\]
Let \(\mathcal A(q,H)\) consist of all shift-stationary ergodic binary laws \(A\) on one-sided infinite sequences with \(A(X_1=1)=q\in(0,1)\) and entropy rate \(H=\lim_n\mathsf H_A(X_1^n)/n\in[0,h(q)]\), where \(\mathsf H\) denotes Shannon entropy. Write \(A_n\) for the prefix law and
\[
 \ell_d(q)=-q\log t-(1-q)\log(1-t),\quad t=\min(q,d),\qquad R(A)=\ell_d(q)-H.
\]

A test of type \(s=\mathrm{det}\) uses only \(x\), and a test of type \(s=\mathrm{rnd}\) may also use an independent uniform variable on \([0,1]\). Write probabilities including this variable when present. A p-value \(p_n\in[0,1]\) is valid for \(\mathcal L_n\) if \(P(p_n\le v)\le v\) for all \(v\in[0,1]\) and \(P\in\mathcal L_n\). Define the best guaranteed rejection probability
\[
 V_{n,s}^{\mathcal L}(\mathcal B,\alpha_n)
 =\sup_{E:\ \mathrm{type}\ s,\ \sup_{P\in\mathcal L_n}P(E)\le\alpha_n}
       \ \inf_{A\in\mathcal B} A(E)
 \qquad(\mathcal L=\mathcal N,\mathcal P).
\]
The event uses only the length-\(n\) data and allowed randomization. The infimum is taken anew at each \(n\). All validity requirements are for fixed horizons. Choosing when to stop after inspecting the history requires separate calibration. In particular, the events at successive horizons need not be nested.

\subsection{Worst-case power}\label{res:power}

Let \(0<\alpha_n<1\), \(\alpha_n\to\alpha\in[0,1)\) and \(-n^{-1}\log\alpha_n\to c\in[0,\infty]\). Write
\[
 z=\max\{u\in[d,1]: D(u\Vert d)\le c\},\qquad
 f_s(u)=
 \begin{cases}
 0 &u=0,\ s=\mathrm{det},\\
 \alpha &0\le u\le z\ \text{in all other cases},\\
 1 &z<u\le1 .
 \end{cases}
\]
The two nulls give the same asymptotic power for a given test type. The test types themselves can differ.
\begin{theorem}[Worst-case power]\label{thm:power}
For each type the limiting value outside criticality is the minimum in (2). Three points suffice and can be necessary for deterministic tests. A single deterministic sequence depending on \(d\) attains the deterministic optimum up to a term tending to zero, including at criticality.
\end{theorem}

\begin{theorem}[Moving alternatives]\label{thm:limit}
For every \(q,H\) as above, every \(s\), and either null,
\[
 V_{n,s}^{\mathcal L}(\mathcal A(q,H),\alpha_n)=W_{n,s}(q,H)+o(1).
 \tag{1}
\]
Except at criticality, \(W_{n,s}\) is the constant
\[
 W_{n,s}=\min_{\nu\in\mathcal F(q,H)}\int f_s\,d\nu, \tag{2}
\]
where
\[
 \mathcal F(q,H)=\left\{\nu\text{ a probability on }[0,1]:
 \int u\,d\nu=q,\quad\int h(u)\,d\nu\ge H\right\}.
\]
For \(H>0\) (1) continues to hold with alternatives restricted at horizon \(n\) to mixing Markov laws of order at most \(n\) with positive probabilities of both next symbols in every length-\(n\) context. Mixing here means \(A(E\cap T^{-j}F)\to A(E)A(F)\) for the shift \(T\) and all events \(E,F\).
\end{theorem}

\begin{proposition}[Support]\label{prop:support}
A minimizer exists on at most three points, with at most one in each of \(\{0\},(0,z],(z,1]\).
\end{proposition}

\begin{theorem}[Independent moves]\label{thm:critical}
Suppose \(q>d\). At \(H=h(q)\) the only source is iid Bernoulli with parameter \(q\). If also \(c=D(q\Vert d)\), replace (2) by
\[
 W_{n,s}=\Phi\!\left(\frac{nD(q\Vert d)+\log\alpha_n}
 {\sqrt{nq(1-q)}\,\log(q(1-d)/(d(1-q)))}\right),
 \tag{3}
\]
where \(\Phi\) is the standard normal distribution function. For some admissible levels (3) oscillates. The difference in (1) still tends to zero.
\end{theorem}

\begin{theorem}[One test for every source]\label{thm:attain}
For each type \(s\) there is one sequence \(p_{n,s}\), depending only on \(d\) besides the allowed inputs, valid for \(\mathcal N_n\) at every fixed horizon. For every fixed \(q,H\) and every level sequence above, the very same sequence satisfies
\[
 \inf_{A\in\mathcal A(q,H)}A(p_{n,s}\le\alpha_n)-W_{n,s}(q,H)\longrightarrow0.
\]
For \(H>0\) this guarantee also holds under the mixing Markov restriction in Theorem~\ref{thm:limit}. No uniformity in the parameters is asserted.

For each fixed \(A\in\mathcal A(q,H)\) these p-values also attain
\[
 -n^{-1}\log p_{n,s}\longrightarrow R(A)\quad A\text{-almost surely}
 \tag{4}
\]
using one independent uniform variable across horizons in the randomized case.
For every nonempty rate class \(\mathcal B_r\) with \(r\ge0\) as defined in the rate-class proposition, the same sequence satisfies \(\inf_{A\in\mathcal B_r} A(p_{n,s}\le\alpha_n)=G_s(p)+o(1)\) with the notation of (6).
\end{theorem}

\begin{theorem}[Converse]\label{thm:rate}
For every such \(A\) and every sequence \(v_n\) valid even just for \(\mathcal P_n\), allow either no randomization or uniform draws independent of the full history, possibly dependent across horizons. Then
\[
 A\!\left(\limsup_{n\to\infty} -n^{-1}\log v_n>R(A)\right)=0.
\]
\end{theorem}

\begin{corollary}[Zero rate]\label{cor:zero}
The rate is zero exactly for independent identically distributed Bernoulli moves with \(q\le d\).
\end{corollary}

\subsection{Explicit consequences}\label{res:rule}

\subsubsection{Positive limiting level}

\begin{proposition}[Randomization]\label{prop:random}
When \(\alpha>0\), \(z=d\). The randomized answer is \(\alpha+(1-\alpha)w\), with \(w=0\) for \(q\le d\) and \(w\) the smallest weight satisfying (5) below in its specified interval for \(q>d\).
\end{proposition}

\begin{lemma}[Threshold]\label{lem:threshold}
Write \(P(u)=(u,h(u))\), \(Q=(q,H)\). Set \(v_*=1\) for \(\alpha\le d\). For \(\alpha>d\), let \(v_*\) be the unique solution in \((d,1)\) of
\[
 \tau(v_*)=\alpha,\qquad
 \tau(v)=\frac{h(d)-d h'(v)}{-\log(1-v)}
 = d+\frac{h(d)+d\log v}{-\log(1-v)},\quad d\le v<1 .
 \tag{P}
\]
Here \(\tau\) is continuous and strictly decreasing from \(1\) at \(d\) to the limit \(d\) at \(1\).
\end{lemma}

\begin{theorem}[Deterministic rule]\label{thm:rule}
For a deterministic minimizer of (2) at positive limiting level, use the first applicable case. Except for the upper-side rule in case 2, take the weights expressing \(Q\) as a convex combination of the displayed graph points, putting the resulting masses at their horizontal coordinates.

\textbf{Case 1.} If \(\alpha>d\) and \(H\le q h(v_*)/v_*\), use \(P(0),P(v)\) with \(v\in[\max(q,v_*),1]\) solving \(q h(v)/v=H\).

\textbf{Case 2.} If \(Q\) is in the closed triangle with vertices \(P(0),P(d),P(v_*)\), use the three vertices when \(\alpha>d\). For \(\alpha\le d\), use the point on the upper side at coordinate \(q\), interpolating between \(P(0),P(d)\) if \(q\le d\) and between \(P(d),P(1)\) otherwise. The entropy integral can then exceed \(H\).

\textbf{Case 3.} In the remaining region with \(q<d\), use \(P(0),P(u)\) with \(q\le u<d\) solving \(q h(u)/u=H\).

\textbf{Case 4.} In the remaining region with \(q>d\), use \(P(d),P(v)\) with \(q\le v<v_*\) solving
\[
 h(d)+(q-d)\frac{h(v)-h(d)}{v-d}=H.
\]

The cases exhaust the domain and the indicated scalar solutions are unique.
\end{theorem}

\begin{proposition}[Three essential frequencies]\label{prop:unique}
When \(\alpha>d\), the open triangle in case 2 is nonempty. Every interior point has \(0<q<1\) and \(0\le H\le h(q)\). The unique minimizing law there assigns positive mass to each of \(0,d,v_*\) and nowhere else.
\end{proposition}

\subsubsection{Vanishing levels and rate classes}

\begin{proposition}[Vanishing levels]\label{prop:vanish}
When \(\alpha=0\) outside (3), both types give zero in (2) for \(q\le z\). For \(q>z\) the answer is the smallest \(w\in[(q-z)/(1-z),1]\) satisfying
\[
 (1-w)h(z)+w h\big(z+(q-z)/w\big)\ge H .
 \tag{5}
\]
\end{proposition}

\begin{proposition}[Rate classes]\label{prop:rateclass}
For every \(r\ge0\) with \(\mathcal B_r=\{A:R(A)\ge r\}\) nonempty among the stationary ergodic sources above, let \(p=\inf\{q\in(0,1):\ell_d(q)\ge r\}\). Then \(V_{n,s}^{\mathcal L}(\mathcal B_r,\alpha_n)\) equals \(G_s(p)+o(1)\), where \(y_+=\max(y,0)\) and
\[
 G_{\mathrm{rnd}}(p)=\alpha+(1-\alpha)\frac{(p-z)_+}{1-z},\qquad
 G_{\mathrm{det}}(p)=
 \begin{cases}
 p &\alpha\ge z,\\
 \alpha p/z &\alpha<z,\ p\le z,\\
 G_{\mathrm{rnd}}(p)&\alpha<z,\ p>z .
 \end{cases}
 \tag{6}
\]
At \(z=1\) the fraction is defined as zero.
\end{proposition}

\begin{corollary}[Quarter and half]\label{cor:quarter}
With \(d=1/4,\ q=1/2\) and \(\alpha_n=1/(n+1)\), the limiting guaranteed power for either test type is \(1/3\) at \(H=0\) and \(1/2\) at \(H=h(1/4)\).
\end{corollary}

\subsection{Finite observations and possible frequency limits}

For a probability \(\mu\) on \(\Omega_n\) draw an edge of weight \(\mu(x)\) from the length-\((n-1)\) prefix to the length-\((n-1)\) suffix of each positive-mass word \(x\). Keep only incident vertices, using the empty word for \(n=1\). Balance means equality of incoming and outgoing weight at every vertex. Put \(J(\mu)=\mathsf H_\mu(X_n\mid X_1^{n-1})\), with empty conditioning allowed.

\begin{proposition}[Finite windows]\label{prop:window}
The exact set of \(A_n\) for \(A\in\mathcal A(q,H)\) consists of the balanced \(\mu\) with strongly connected graph, \(\mu(X_1=1)=q\) and \(J(\mu)\ge H\). Its closure in total variation drops just the connectivity condition. For \(H>0\) every such connected law has a finite-order Markov realization. For a strictly positive exchangeable \(\mu\) (invariant under all coordinate permutations), order at most \(n\) with positive transitions and mixing suffices when \(H>0\).
\end{proposition}

\begin{proposition}[Frequency limits]\label{prop:limits}
Every weak subsequential limit of the laws of \(U_n\) under arbitrary choices \(A^{(n)}\in\mathcal A(q,H)\) belongs to \(\mathcal F(q,H)\). Every member of \(\mathcal F(q,H)\) occurs as a full-sequence weak limit for some such choices. The same holds with the mixing order restriction above if \(H>0\).
\end{proposition}

\begin{corollary}[Hidden rate]\label{cor:hide}
In particular, at any \(n\) and any \(H\in[0,h(q)]\), some source in \(\mathcal A(q,H)\) has exactly the prefix \(B_{n,q}\). For \(q\le d\) and \(H<h(q)\), even a positive rate in (4) permits worst-case rejection probability at most \(\alpha_n\) at every \(n\).
\end{corollary}

\subsection{Likelihood comparison for the market model}

\begin{proposition}[Likelihood cost]\label{prop:price}
For \(M_n(x)=\sup_{P\in\mathcal N_n}P(x)\) and \(C_n(x)=\sup_{P\in\mathcal P_n}P(x)\), the pointwise likelihood cost accompanying (4) satisfies
\[
 \max_x\frac{M_n(x)}{C_n(x)}
 =(\kappa(d)+o(1))\sqrt n,\qquad
 \kappa(d)=\max_{0<u<d}\sqrt{2\pi u(1-u)}
 \left(1-\frac{u(1-d)}{(1-u)d}\right).
\]
Thus the logarithm of the maximum ratio is \(\frac12\log n+\log\kappa(d)+o(1)\). All asymptotics fix \(d\).
\end{proposition}

\subsection{Corollary for a longer efficiency horizon}

\begin{corollary}[Later horizons]\label{cor:horizon}
For integers \(N=n+m\ge n\), let \(\mathcal N_{n,N}\) consist of the restrictions of laws in \(\mathcal N_N\) to their first \(n\) moves. Then \(\mathcal P_n\subseteq\mathcal N_{n,N}\subseteq\mathcal N_n\). All conclusions about optimal power, validity of the constructed p-values and almost sure evidence rates apply with this null for any choice \(N=N(n)\ge n\).
\end{corollary}

\begin{proposition}[Exchangeable prefixes]\label{prop:exchange}
For \(m\ge1\) and every exchangeable law \(P\) on \(\Omega_N\),
\[
 P(X_1^n=x)\le\sqrt{\pi/e}\sqrt{N/m}\,B_{n,K(x)/n}(x).
\]
\end{proposition}

\begin{proposition}[Horizon price]\label{prop:long}
Define the likelihood price
\[
 \Lambda(n,m)=\max_{x\in\Omega_n}\sup_{P\in\mathcal N_{n,N}}\frac{P(x)}{C_n(x)}.
\]
For \(m\ge0\), the ratio is at most \(2\) whenever \(K(x)\ge nd\). For \(m\ge1\),
\[
 \Lambda(n,m)\le\max\{2,\sqrt{\pi N/(e m)}\}.
\]
For fixed \(d\) and \(m\to\infty\) with \(m/n\to0\),
\[
 \Lambda(n,m)=(\sqrt{\pi/e}+o(1))\sqrt{n/m}.
\]
Thus a proportional extension of the horizon keeps the likelihood price bounded while leaving the limiting worst-case power unchanged.
\end{proposition}

\section{Proofs}
\subsection{Realizing a finite window at a prescribed entropy rate}\label{step:1}

The conditional entropies \(h_j=\mathsf H(X_{j+1}\mid X_1^j)\) decrease by stationarity and conditioning. Their averages are normalized block entropies, so \(J=h_{n-1}\ge H\). Stationarity gives balance. Each positive edge lies on a cycle, since otherwise the vertices reachable from its head have excess inflow. Thus a path stays in one strong component, which ergodicity makes unique.

Conversely, give each vertex its outgoing mass and choose outgoing edges proportionally to weight. Balance makes this chain stationary, and irreducibility gives ergodicity even with periodicity. Emitting last bits recovers the edge as the last \(n\) outputs by overlap, also for \(n=1\). This Markov extension \(P^+\) has rate \(J\) by the chain rule. See also the marginal and maximal-entropy results in \cite{invariant,extension}.

For rate zero, express \(\mu=\sum a_i\mu_i\) as a convex combination of rational balanced laws of identical support. Indeed Gaussian elimination gives rational affine coordinates for the balance and normalization equations on that support. A small box with rational corners surrounding the point preserves positivity, with a singleton in dimension zero. Clear denominators by \(L\). For each \(i\) take an Euler circuit with edge multiplicities \(L\mu_i(x)\) from a common vertex.

Partition the circle into intervals of lengths \(a_i\). A uniform point selects the circuit, an independent uniform offset in \(\{0,\dots,L-1\}\) selects the edge. Advance one edge at a time, rotating the point by a fixed irrational angle modulo one whenever the offset wraps. This preserves product measure. Invariant events have equal sections at every offset and the common section is rotation invariant, hence trivial by ergodicity of irrational rotation. The seams match, so the output law \(P^0\) has window probabilities \(\sum_i a_i L\mu_i(x)/L=\mu(x)\). For fixed offset the first \(m\) bits are determined by the interval between consecutive translated partition endpoints for at most \(m+1\) rotations. Thus there are \(O(L(m+1))\) possible blocks and the rate is zero.

For \(0<H<J\) take \(m\ge n\) with \(h_m(P^0)<H\). Mix the two laws on \(m+1\) bits. Conditional entropy varies continuously from below \(H\) to \(J\) as the weight on \(P^+\) increases. At equality the support consists of all legal paths since \(P^+\) gives each positive mass. They communicate by joining terminal to initial vertices. The Markov extension of this mixture realizes \(H\) with unchanged \(n\)-window.

For positive exchangeable \(\mu\), append the first bit of the current word with probability \(1-\lambda\), otherwise sample the last bit conditional on the preceding \(n-1\) under \(\mu\), using the current suffix. Rotation preserves \(\mu\) by exchangeability and resampling by balance. Conditional entropy varies continuously from zero to \(J\). Every positive target uses \(\lambda>0\), making the \(n\)-step transition matrix positive and the output mixing.

The remaining conditions are closed. Smoothing with \(B_{n,q}\) gives full support and preserves them by concavity of conditional entropy. This proves closure. The smoothing law itself admits every rate up to \(h(q)\) and belongs to the product null when \(q\le d\), proving the hiding bound.

\subsection{Which down fractions can appear?}\label{step:2}

For any such source,
\[
 nH\le\mathsf H(X_1^n)
 \le \log(n+1)+\mathbb E\log\binom nK
 \le \log(n+1)+n\mathbb E h(U_n).
 \tag{7}
\]
The middle inequality conditions on \(K\), and the last uses the binomial probability at its fitted parameter being at most one. Also \(\mathbb E U_n=q\). Bounded continuity of \(u,h(u)\) puts every weak subsequential limit of the frequency laws in \(\mathcal F(q,H)\) of (2).
Conversely \(L_n(\nu)=\int B_{n,u}\,\nu(du)\) for \(\nu\in\mathcal F(q,H)\) is exchangeable of mean \(q\), with \(J\ge\int h\,d\nu\) by conditioning on \(u\). Smooth with weight \(1/(n+1)\) of \(B_{n,q}\) and apply Section~\ref{step:1}, including the mixing restriction for \(H>0\). Before smoothing, \(\mathbb E(U_n-u)^2\le1/(4n)\), so the frequency laws converge weakly to \(\nu\) even after smoothing. At each fixed horizon one may instead send the weight to zero. By linearity in the prefix law, worst power is at most power under \(L_n(\nu)\).

The set \(\mathcal F(q,H)\) is compact for weak convergence and contains \(\delta_q\). The cost \(f_s\) of (2) is bounded and lower semicontinuous, so the minimum is attained. On each of the three specified cells replace the conditional distribution, when present, by its mean. This keeps the mean in the cell, preserves cost, and increases or preserves the entropy integral by concavity. This proves the support bound.

\subsection{Upper bounds on guaranteed power}\label{step:3}

Write \(e_n(u)\) for rejection probability under \(B_{n,u}\) of arbitrary power-null valid tests. Continuity gives \(e_n(u)\le\alpha_n\) on \([0,d]\), with \(e_n(0)=0\) for deterministic tests. If \(d<u\le1\) and \(D(u\Vert d)<b'<c\), the log likelihood ratio against \(d\) exceeds \(nb'\) with probability tending to zero by the law of large numbers. The remaining rejection probability is at most \(e^{nb'}\alpha_n\to0\).

Divergence increases strictly above \(d\). Hence \(\limsup e_n\le f_s\) except possibly at \(z>d\) with \(D(z\Vert d)=c\). Integrate over the finite minimizer. To handle an exceptional atom when \(H<h(q)\), mix in weight \(\eta>0\) of \(\delta_q\) for entropy slack. Move all mass \(a'\) at \(z\) to \(z-\epsilon>d\), then mix in weight \(a'\epsilon/(1-q+a'\epsilon)\) of \(\delta_1\) to restore the mean. Continuity preserves feasibility for small \(\epsilon\). Charge the restoring mass one, even at \(z=1\), then take the limsup and send \(\epsilon,\eta\) to zero in order. When \(H=h(q)\) strict concavity forces \(\delta_q\), leaving only (3). Near optimizers give the same bounds for the suprema.

\subsection{Construction of one test at all levels}\label{step:4}

Write \(k=K(x)\). The binomial upper tail \(T_n=\Pr\{\mathrm{Bin}(n,d)\ge k\}\) is valid since its increasing event indicator has nonpositive covariance with the decreasing tilt (use two independent copies). For \(U_n\ge d\),

\[
 T_n\le\exp[-nD(U_n\Vert d)] .
 \tag{8}
\]
This follows by minimizing \((1-d+de^v)^n e^{-vk}\) over \(v\ge0\), taking a limit for \(k=n\).

The second is \(B_n^*=\min(1,M_n/Q_n)\), with \(M_n\) the null likelihood supremum and \(Q_n\) the positive code distribution given in Section~\ref{step:7}. Since \(\mathbb E_P(Q_n/M_n)\le\sum_x Q_n(x)=1\) for every null \(P\), Markov's inequality gives validity.

The third, \(S_{n,s}\), is an independent uniform draw for randomized tests. Here is the deterministic version. Put
\[
 m=\min(n,4+\lfloor\sqrt{\log(n+1)}\rfloor),\qquad
 L=\lfloor\sqrt m\rfloor .
\]
Look for the marker \(10^{m-1}\), a one followed by \(m-1\) zeros. If the first full occurrence starts at position \(j\), let the score be \(Y=(1+((j-1)\bmod L))/L\). If absent let \(Y=0\). Define
\[
 S_{n,\mathrm{det}}(x)=\Pr\{Y(X)\le Y(x)\mid K(X)=k\},
 \tag{9}
\]
using the uniform distribution on words of count \(k\). The cumulative rank including ties is conditionally valid. Every null has exactly this conditional distribution.

With \(w_n=1/(n+3)\), use
\[
 p_{n,s}=\min\{1,\ T_n/w_n,\ B_n^*/w_n,\ S_{n,s}/(1-2w_n)\}.
 \tag{10}
\]
The union bound proves validity. No input to (10) depends on the source or significance sequence.

\subsubsection{Why the deterministic score works}

For every compact subinterval of \((0,1)\), uniformly over words with \(k/n\) in it,
\[
 S_{n,\mathrm{det}}(x)\le Y(x)+o(1).
 \tag{11}
\]
Under this count law let \(a_j\) be the chance of a first marker at position \(j\). These probabilities decrease weakly, since dropping the first position relaxes the no-earlier-start condition and shifted segments have the same law. For \(n\ge2m-1\), starts at positions 1 through \(m\) are disjoint and equiprobable, so \(a_1\le1/m\). The centered indicator of any initial segment of the residues has partial sums bounded by \(L\). Summation by parts bounds its excess mass by \(La_1\).

For \(k/n=u\in[\delta,1-\delta]\), disjoint blocks under \(B_{n,u}\) each have marker probability at least \(\delta^m\). Conditioning on count \(k\) costs at most \(n+1\) since \(k\) is a mode by consecutive mass ratios. Absence thus costs at most \((n+1)\exp(-\lfloor n/m\rfloor\delta^m)=o(1)\) since \(m=O(\sqrt{\log n})\). Together with \(L/m\to0\) this proves (11).

Let \(I_n\) indicate rejection by (10). For every nonnegative continuous \(\psi\) supported compactly in \((0,1)\), uniformly over stationary laws,
\[
 \mathbb E[\psi(U_n)I_n]\ge\alpha\,\mathbb E\psi(U_n)-o(1). \tag{12}
\]
Indeed scan \(L\) successive windows. Discard marker starts at positions \(1,\dots,L-1\) and \(n-m+2,\dots,n-m+L\), at cost at most \(2L/m\), since among \(m\) consecutive positions at most one marker starts, so by stationarity each position has a start with probability at most \(1/m\). The windows now share a first marker or all lack one. Scores traverse the grid exactly once or are all zero. Frequencies differ by at most \(L/n\), so on the first weight's support all stay in a common interior compact interval eventually. For \(0<b'<\alpha\), scores through \(b'\) ensure rejection by (11), giving fraction at least \(\lfloor b'L\rfloor/L\). Average the weighted indicators by stationarity, replacing weights by the first using uniform continuity. Let \(b'\uparrow\alpha\). Zero level is immediate. Randomization gives (12) directly on all of \([0,1]\).

\subsection{Matching lower bounds and the critical case}\label{step:5}

For any sequence of stationary sources, take a subsequence along which the measures
\[
 \nu_n(B)=\Pr(U_n\in B),\qquad
 \rho_n(B)=\Pr(U_n\in B,\ I_n=1)
\]
converge weakly to \(\nu,\rho\). Such subsequences exist by compactness on \([0,1]\), and \(0\le\rho\le\nu\). By (12), \(\rho\ge\alpha\nu\) on \((0,1)\) in the deterministic case and everywhere in the randomized case, by testing against nonnegative continuous functions with compact support in the respective sets. On every compact subset of \((z,1]\), (8) forces rejection for all sufficiently large \(n\), since the minimum divergence there exceeds \(c\), and \(-n^{-1}\log(w_n\alpha_n)\to c\). This assertion is vacuous for \(z=1\). Testing against continuous functions supported there gives \(\rho=\nu\) on \((z,1]\). At \(z=1\) we have \(\alpha=0\). In all cases
\[
 \lim\Pr(I_n=1)=\rho([0,1])\ge\int f_s\,d\nu
 \tag{13}
\]
along the subsequence. For fixed \(q,H\), Section~\ref{step:2} puts \(\nu\) in \(\mathcal F(q,H)\). Applying this to sources within \(1/n\) of each infimum along a subsequence realizing the liminf proves the lower bound in (2). The same bound holds for the restricted families. The upper bounds of Section~\ref{step:3} applied even to the power null, so this proves all comparisons outside (3).

If \(H=h(q)\), all \(h_j=h(q)\). Equality in the conditioning inequality means independence of each next bit from its whole past block, hence the source is iid Bernoulli with parameter \(q\). In the remaining case \(q>d,\ c=D(q\Vert d)\), set
\[
 Z_n=\log(B_{n,q}/B_{n,d}),\quad
 \sigma=\sqrt{q(1-q)}\log(q(1-d)/(d(1-q)))>0,\quad b_n=-\log\alpha_n.
\]
Under \(B_{n,q}\), \(Z_n\) is a sum of iid terms of mean \(D(q\Vert d)\) and variance \(\sigma^2\). For any admissible test, its power is at most
\[
 \Pr_q\{Z_n\ge b_n-n^{1/4}\}+e^{-n^{1/4}}
\]
by integrating against \(B_{n,d}\) on the complement. Conversely \(B_{n,d}(K\ge k)\le e^{-Z_n(k)}\), since the likelihood ratio is increasing in \(k\) and has expectation one under \(B_{n,d}\). Thus (10) rejects whenever \(Z_n\ge b_n+\log(1/w_n)\). Both shifts are \(o(\sqrt n)\). The central limit theorem for the standardized sum has uniform distribution-function convergence by continuity of the normal limit, also for left limits. These two bounds yield (3) up to \(o(1)\) even for oscillating standardized thresholds.

For example, take \(-\log\alpha_n=(n+(-1)^n\sqrt n/2)D(q\Vert d)\). The normal arguments alternate between opposite nonzero constants. In both regimes the same test lies between the lower guarantee and the product-null optimum, also under the stated mixing restriction since the upper bounds used smoothed mixtures or the iid source.

\subsection{Evaluating the power formulas}\label{step:6}

For \(\alpha=0\) minimize \(w=\nu((z,1])\). If \(q\le z\) take \(\delta_q\). Otherwise \(w\ge(q-z)/(1-z)\). For \(w<1\) let the two conditional means be \(u\le z\) and \(v=(q-(1-w)u)/w>z\). Jensen bounds the entropy by \((1-w)h(u)+wh(v)\), increasing in \(u\) since the interior derivative is \((1-w)(h'(u)-h'(v))>0\). At \(u=z\) both means remain feasible and atoms attain this bound. At \(w=1\) take \(\delta_q\). Continuity gives (5) and its least feasible weight. For \(\alpha>0\), \(c=0\) gives \(z=d\), so the randomized answer follows by affine rescaling.

For (P), put \(L(v)=-\log(1-v)=h(v)-vh'(v)\), \(N(v)=h(d)+d\log v\). Then \(\tau=d+N/L\) has the stated endpoint values. Its derivative times \((1-v)L^2\) equals \(d(1-v)L/v-N\), zero at \(d\) and strictly decreasing since \(((1-v)L/v)'=(v-L)/v^2<0\) and \(N'>0\). Thus the interior root is unique when \(\alpha>d\).

The ratio \(h(x)/x\) decreases strictly by derivative \(-L(x)/x^2\), as does the secant slope from \(P(d)\) to \(P(v)\) for \(v>d\) by strict concavity. Hence case 1 covers the region below or on the extended base through \(P(v_*)\) when \(\alpha>d\), including all \(q>v_*\), with the specified unique root by continuity. The remaining points lie in the triangle or above its two upper sides. The same monotonicities interpolate uniquely from each side to the graph, giving cases 3 and 4.

For optimality, if an affine function \(l\) and \(\lambda\ge0\) satisfy
\[
 l(x)\le f_{\mathrm{det}}(x)-\lambda h(x)\quad(0\le x\le1),
 \tag{14}
\]
then \(l(q)+\lambda H\) is a lower bound for every feasible cost. A mixture with mean \(q\), entropy integral \(H\) and support on contacts attains it. We give the lines explicitly.

\textbf{Cases 1 and 2.} For \(v_* \le v<1\) take \(\lambda=1/L(v)\) and the tangent \(l(x)=-\lambda h'(v)x\) to \(1-\lambda h(x)\) at \(v\). The gap on \((0,d]\) decreases strictly by concavity of \(h\), reaching \(\alpha-\tau(v)\ge0\). At \(v=1\) in case 1 use \(l(x)=x,\lambda=0\). For \(v=v_*<1\) the only contacts are \(0,d,v_*\) by strict convexity on each positive interval. Equality requires entropy \(H\) since \(\lambda>0\). Strict concavity makes the triangle nondegenerate and places its interior below the graph, with unique positive weights. If \(\alpha\le d\), the interpolation through \((0,0),(d,\alpha),(1,1)\) is a convex minorant. Jensen gives its value at \(q\), attained by the upper side whose height is at least \(H\).

\textbf{Cases 3 and 4.} In case 3 use the tangent to \(\alpha-\lambda h\) at \(u\) with \(\lambda=\alpha/L(u)\). It passes through zero and the cost increases above \(d\). In case 4 use the tangent to \(1-\lambda h\) at \(v\) with \(\lambda=(1-\alpha)/(h(v)+(d-v)h'(v)-h(d))\). Strict concavity makes the denominator positive. It equals \(L(v)(1-\tau(v))\). The low-interval gap decreases to zero at \(d\), and the intercept is therefore \((\alpha-\tau(v))/(1-\tau(v))<0\) since \(v<v_*\). This proves (14) in each case.

For \(\mathcal B_r\) possible means are exactly those with \(\ell_d(q)\ge r\), by availability of zero entropy. Formula (6) gives nondecreasing convex minorants of \(f_s\). They interpolate contact values at \(0,z,1\), omitting \(z\) for deterministic \(\alpha\ge z\). At \(z=1\) both costs vanish. Hence Jensen and mixtures of adjacent contacts give (2) at \(H=0\) equal to \(G_s(q)\). Every limit in (13) has mean at least \(p\), giving the lower bound \(G_s(p)\). Only this infimum matters: for \(d>1/2\) the function \(\ell_d\) is not monotone. Apply (1) at zero entropy along admissible means approaching \(p\) for the reverse bound by continuity, including \(p=0\).

\subsection{Likelihood cost and the almost sure rate of the same tests}\label{step:7}

Indeed \(db+(1-d)a=1\) gives the displayed \(d\) in \((0,1)\). Conversely take \(b=1/2\) and \(a=(1-db)/(1-d)\). With \(z'=(b/a)^\gamma\), normalizing the power tilt gives Bernoulli parameter \(dz'/(1-d+dz')\), exactly the interval \((0,d]\). Maximizing the product mass over its closure gives \(C_n(x)=B_{n,\min(k/n,d)}(x)\) by differentiating its log on \((0,1)\) and checking the endpoints.

Let \(b_{n,j}(u)=\binom nj u^j(1-u)^{n-j}\) and \(F_n(k)=\sum_{j\le k}b_{n,j}(d)\). The truncation mixture of Jauch, Barrientos, Peña and Matteson~\cite{tilt} follows here by putting \(g(n+1)=0\) and expanding \(g(k)=\sum_{j\ge k}(g(j)-g(j+1))\). Each conditional law \(B_{n,d}(\cdot\mid K\le j)\) has mixture weight \((g(j)-g(j+1))F_n(j)/Z_g\) and is itself a limit by using \(\mathbf{1}_{\{K\le j\}}+\epsilon\) as tilt. At a word of count \(k\), the best truncation is \(j=k\), so
\[
 M_n(x)=B_{n,d}(x)/F_n(k),\qquad
 \frac{M_n(x)}{C_n(x)}
 =\begin{cases}
 [b_{n,k}(k/n)S_{n,k}]^{-1}& k\le nd,\\
 1/F_n(k)& k>nd,
 \end{cases}\qquad S_{n,k}=F_n(k)/b_{n,k}(d).
 \tag{15}
\]
At zero count the ratio is one. For \(k/n\to u\in(0,d)\) the backward ratios \(i(1-d)/((n-i+1)d)\), \(i\le k\), tend at fixed distance from \(k\) to \(r=u(1-d)/((1-u)d)<1\) and are eventually bounded above by a constant below one. Geometric domination gives \(S_{n,k}\to1/(1-r)\), as in \cite{tails}. Stirling gives \(1/(\sqrt n b_{n,k}(k/n))\sim\sqrt{2\pi u(1-u)}\) and bounds this reciprocal by a constant times \(\sqrt{(k/n)(1-k/n)}\) for all interior counts. Thus the scaled ratio vanishes near zero. At \(d\) from below arbitrarily many fixed backward terms approach one, so \(S_{n,k}\to\infty\). Above \(nd\), \(F_n(k)\ge F_n(\lfloor nd\rfloor)\to1/2\) by the central limit theorem. Compactness along maximizing subsequences and rounding an interior maximizer now give the stated positive maximum and its logarithmic form.

For completeness construct \(Q_n\) by mixing over orders \(j\ge0\) with weights \(2^{-j-1}\). At order \(j\) use fair independent initial bits up to time \(\min(j,n)\), then independent uniform \([0,1]\) down parameters, one drawn once for each \(j\)-bit history. Conditional on these parameters use the one indexed by the last \(j\) bits at each step. This defines a positive normalized word law. For \(j<n\), integration gives the mass
\[
 2^{-j}\prod_{w\in\{0,1\}^j}
 \left[(N_w+1)\binom{N_w}{N_{w1}}\right]^{-1},
\]
where \(N_{wi}\) counts overlapping occurrences of context \(w\) followed by \(i\) and \(N_w=N_{w0}+N_{w1}\). This is the integral of the corresponding Bernoulli factors, with empty products of observations contributing one. For each fixed \(j\),
\[
 -\log Q_n\le (2j+1)\log 2+2^j\log(n+1)
  +\sum_{N_w>0}N_w h(N_{w1}/N_w).
\]
For fixed \(j\) the ergodic theorem on finite words gives almost sure convergence of the sum divided by \(n\) to \(h_j\), since zero-frequency contexts contribute vanishing weight. Take the countable infimum to get \(\limsup -n^{-1}\log Q_n\le H\). Since \(U_n\to q\), (15) gives \(-n^{-1}\log M_n\to\ell_d(q)\). Thus (10) attains liminf at least \(R=h(q)-H+D(q\Vert t)\), as \(\log(1/w_n)=o(n)\). Both summands are nonnegative, with simultaneous equality exactly for iid moves at \(q\le d\).

Conversely, Shannon--McMillan--Breiman for a fixed stationary ergodic finite-alphabet law \(A\) and frequency convergence give \(n^{-1}\log(A_n/B_{n,t})\to R\) almost surely. For \(\epsilon>0\) the likelihood ratio is eventually at most \(e^{n(R+\epsilon/2)}\). On this event, rejection at \(e^{-n(R+\epsilon)}\) has joint probability under \(A\) at most \(e^{-n\epsilon/2}\) by validity at \(t\) and change of measure, with the same independent uniform factor if used. Borel--Cantelli and countably many \(\epsilon\downarrow0\) give the converse and hence (4), without independence across horizons.

\subsection{Corollary for a longer efficiency horizon}\label{step:8}

Products extend unchanged in parameter. The induced tilt \(\mathbb E[g(k+Y)]\), \(Y\sim\mathrm{Bin}(m,d)\), remains positive and nonincreasing. The inclusions and hence both power and evidence bounds follow for any extension sequence.

Take \(m\ge1\). Conditional on a total of \(i\) ones, exchangeability gives a word \(x\) of length \(n\) with \(k\) ones prefix probability \(\binom m l/\binom N i\), where \(l=i-k\). It is zero unless \(0\le l\le m\). For any \(0<w<1\), cancellation gives
\[
 \frac{\binom m l}{\binom N i\, B_{n,k/n}(x)}
 =\frac{b_{n,k}(w)}{b_{n,k}(k/n)}
   \frac{b_{m,l}(w)}{b_{N,i}(w)}.
 \tag{16}
\]
The first factor is at most one. For \(j\ge0,\ r\ge1\) put

\[
 c_j=\frac{\sqrt{2\pi}(j+1/2)^{j+1/2}e^{-j-1/2}}{j!},\qquad
 E_r=\frac{\sqrt{2\pi/r}(r+1)^{r+1}e^{-r-1}}{r!},\qquad
 \psi(r)=E_r/c_r .
\]
The consecutive log difference of \(c_j\), extended to real \(j\) after factorial cancellation, has derivative \(\int_{j+1/2}^{j+3/2}dy/y-1/(j+1)>0\) by strict convexity. Thus \(c_j\) is log-convex and decreases to one by Stirling. Also \((\log\psi)'=\log((r+1)/(r+1/2))-1/(2r)<0\).

The maximum of \(\sqrt{2\pi r w(1-w)}\,b_{r,j}(w)\) occurs at \(w=(j+1/2)/(r+1)\) by differentiating its logarithm. Substitution yields
\[
 \frac1{\psi(r)}\le \frac{c_j c_{r-j}}{E_r}
      =\max_w\sqrt{2\pi r w(1-w)}\,b_{r,j}(w)
      \le \frac{c_0}{\psi(r)}.
\]
Indeed \(c_jc_{r-j}\ge c_r\) by monotonicity and log-convexity gives the upper bound at the endpoints. Evaluate (16) at \(w=(i+1/2)/(N+1)\) to obtain \(c_0\sqrt{N/m}\,\psi(N)/\psi(m)\le\sqrt{\pi N/(em)}\). Average over totals \(i\). This gives the desired bound against \(C_n\) for \(k\le nd\).

For \(k\ge nd\), the prefix inclusion and (15) bound the ratio by \(1/F_n(k)\). Here \(F_n(k)\ge1/2\) by the integer-mean binomial median property (see Kaas and Buhrman~\cite{median}). We give the details. By coupling the Bernoulli trials with uniform draws it suffices to increase \(d\) to \(k/n\). For \(0<k\le s=n-k\), put \(p_i=b_{n,i}(k/n)\), extended by zero outside the support. For \(1\le j\le k\) define \(R_j=p_{k+j}/p_{k-j}\) with \(R_0=1\). For \(0\le j<k\),
\[
 \frac{R_{j+1}}{R_j}
 =\frac{1+1/s-j(j+1)/s^2}{1+1/k-j(j+1)/k^2}.
\]
The sign of this ratio minus one is the sign of \((1/k-1/s)[j(j+1)(1/k+1/s)-1]\). Hence \(R_j\) first weakly decreases then weakly increases. The differences \(\Delta_j=p_{k+j}-p_{k-j}\), \(1\le j\le s\), pass at most once from nonpositive to nonnegative, including \(j>k\). Since \(\sum j\Delta_j=0\) by the mean, \(\sum\Delta_j\le0\) (compare weights to a positive constant at the crossing, or all terms vanish). This gives \(\Pr(X\le k)\ge1/2\). For the other side, \(p_{k-1}/p_k=s/(s+1)<1\), and for \(1\le j<k\) the successive multipliers of \(p_{k-j}/p_{k+j-1}\) satisfy
\[
 \frac{p_{k-j-1}}{p_{k-j}}\frac{p_{k+j-1}}{p_{k+j}}
 =\frac{k-j}{s+j+1}\frac{k+j}{s-j+1}\frac{s^2}{k^2}
 =\frac{1-j^2/k^2}{(1+1/s)^2-j^2/s^2}<1 .
\]
Thus \(p_{k-j}\le p_{k+j-1}\) for \(1\le j\le k\). Summing gives \(\Pr(X<k)\le\Pr(X\ge k)\). Reflection now gives the result for \(k>s\), with degenerate endpoints immediate. This proves the upper bound on \(\Lambda(n,m)\).

For the sharp regime \(m\to\infty,\ m=o(n)\), choose \(k\) nearest \(n/(2m)\), so \(k\to\infty\) and \(u=k/n\to0\). The length-\(N\) truncation at \(k\) is a limit of null laws as in Section~\ref{step:7}. Its prefix probability at this word is \(B_{n,d}(x)(1-d)^m/F_N(k)\). Put \(w=k/N\) and \(r=w(1-d)/((1-w)d)\to0\). Every backward ratio from count \(k\) is at most \(r\), hence \(F_N(k)\le b_{N,k}(d)/(1-r)\) eventually. Dividing by \(C_n(x)=B_{n,u}(x)\) and using (16) with \(l=0\) gives
\[
 \Lambda(n,m)\ge(1-r)e^{-nD(u\Vert w)}
 \frac{(1-w)^m}{b_{N,k}(w)} .
\]
By \(\log t\le t-1\), \(nD(u\Vert w)\le n(u-w)^2/[w(1-w)]=O(k(m/n)^2)=o(1)\). Since \(mw\to1/2\) and \(w\to0\), \((1-w)^m\to e^{-1/2}\). Stirling gives \(1/b_{N,k}(w)\sim\sqrt{2\pi k(1-w)}\sim\sqrt{\pi n/m}\). The lower bound matches the upper bound because \(N/n\to1\) and \(n/m\to\infty\).

\section{A check on the two predicted powers}
At \(z=d=1/4\) and \(q=1/2\), the smallest feasible weight at zero entropy is \((q-d)/(1-d)=1/3\). At \(H=h(d)\), use the symmetry \(h(1-d)=h(d)\). Equal masses at \(d\) and \(1-d\) satisfy the constraints. For smaller weights the right atom must exceed \(1-d\), where its entropy is strictly smaller. This proves the second answer. For an upper support point \(v\), the mean fixes its mass \(w=(q-d)/(v-d)\). Substitution gives
\[
\begin{array}{c|cc}
 v & 1 & 1-d\\ \hline
 w & \val{free_num}/\val{free_den} & \val{constrained_num}/\val{constrained_den}
\end{array}
\]
in exact rational arithmetic. Neither mixture is asserted to be the law of the limiting sample frequency of one ergodic process. Each describes a sequence of finite observations from potentially different processes.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{One\penalty5000{}Price\penalty5000{}History\penalty5000{}Versus\penalty5000{}Every\penalty5000{}Risk} ($928$ audited declarations in the sealed snapshot) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $7$ of $7$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $22$ of $22$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 22/22 exact (automated check only). Witnesses (OnePriceHistoryVersusEveryRisk/axioms.out): 21 of 21 binder-inhabitation checks and 3 standalone sanity checks checked by the kernel build.
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($53$ definitions, $22$ theorem signatures), $21$ of $21$ binder-inhabitation checks and $3$ standalone sanity checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/what-one-price-history-can-guarantee}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Proposition~\ref{prop:market}: Pricing laws & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}market\_\allowbreak{}model} \\
Theorem~\ref{thm:power}: Worst-case power & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}worst\_\allowbreak{}case\_\allowbreak{}power} \\
Theorem~\ref{thm:limit}: Moving alternatives & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}best\_\allowbreak{}power\_\allowbreak{}limit} \\
Proposition~\ref{prop:support}: Support & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}three\_\allowbreak{}frequencies\_\allowbreak{}suffice} \\
Theorem~\ref{thm:critical}: Independent moves & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}critical\_\allowbreak{}case} \\
Theorem~\ref{thm:attain}: One test for every source & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}simultaneous\_\allowbreak{}attainment} \\
Theorem~\ref{thm:rate}: Converse & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}evidence\_\allowbreak{}rate\_\allowbreak{}converse} \\
Corollary~\ref{cor:zero}: Zero rate & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}evidence\_\allowbreak{}rate\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}iff} \\
Proposition~\ref{prop:random}: Randomization & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}positive\_\allowbreak{}level\_\allowbreak{}randomized} \\
Lemma~\ref{lem:threshold}: Threshold & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}threshold\_\allowbreak{}function} \\
Theorem~\ref{thm:rule}: Deterministic rule & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}deterministic\_\allowbreak{}rule} \\
Proposition~\ref{prop:unique}: Three essential frequencies & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}three\_\allowbreak{}frequencies\_\allowbreak{}necessary} \\
Proposition~\ref{prop:vanish}: Vanishing levels & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}vanishing\_\allowbreak{}level} \\
Proposition~\ref{prop:rateclass}: Rate classes & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}rate\_\allowbreak{}class\_\allowbreak{}power} \\
Corollary~\ref{cor:quarter}: Quarter and half & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}quarter\_\allowbreak{}half\_\allowbreak{}example} \\
Proposition~\ref{prop:window}: Finite windows & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}finite\_\allowbreak{}windows} \\
Proposition~\ref{prop:limits}: Frequency limits & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}frequency\_\allowbreak{}limits} \\
Corollary~\ref{cor:hide}: Hidden rate & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}hidden\_\allowbreak{}rate} \\
Proposition~\ref{prop:price}: Likelihood cost & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}likelihood\_\allowbreak{}cost} \\
Corollary~\ref{cor:horizon}: Later horizons & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}longer\_\allowbreak{}horizon\_\allowbreak{}limits} \\
Proposition~\ref{prop:exchange}: Exchangeable prefixes & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}exchangeable\_\allowbreak{}prefix\_\allowbreak{}bound} \\*
Proposition~\ref{prop:long}: Horizon price & Lean Kernel & \texttt{One\allowbreak{}Price\allowbreak{}History\allowbreak{}Versus\allowbreak{}Every\allowbreak{}Risk.\allowbreak{}longer\_\allowbreak{}horizon\_\allowbreak{}likelihood} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Prior work and scope}

Ramdas et al.~\cite{ramdas} and Vovk~\cite{batch} study sequential and batch tests of exchangeability against Markov alternatives. Pairwise betting~\cite{pairs} and invariant e-values~\cite{koning} also exploit symmetry. Here ranks within count classes give validity, while overlapping windows give power even when the alternative changes. Tests based on universal codes~\cite{serial,time,adaptive} treat one fixed source at a time. Boris Ryabko~\cite{fair} obtains the fair-coin exponent of one minus entropy rate in bits. In (4) the reference product instead fits the marginal subject to a pricing ceiling. Ram and Ramdas~\cite{wealth} consider optimal wealth growth for iid laws.

Work on uniform testing~\cite{uniform} and on weak and strong consistency~\cite{weak} asks whether a test between families of ergodic laws is right in the limit. Larsson, Ruf and Ramdas~\cite{testable} give an exact value for arbitrary hypotheses. By their Theorem~1.5 the infimum over all tests of the sum of the two worst-case error probabilities is one minus the total variation distance between the convex hulls, closed in the weak-\(*\) topology of bounded finitely additive measures. So a test whose least power exceeds its size by more than \(\varepsilon\) exists exactly when this distance exceeds \(\varepsilon\). Their value adds the two errors and leaves the distance to be found. Here the level is prescribed, and we compute the limiting power for the pricing nulls. The sources come from marginal extension~\cite{pivato}. The marker argument only needs approximate frequencies of ranks under shifts, unlike exact fair-bit extraction~\cite{peres}.

For binary events Vovk~\cite{randomness}, equation (22), bounds exchangeable upper probability by \(1.5\sqrt n\) times unrestricted iid upper probability. See also \cite{finite} and the hypergeometric density bounds of \cite{ratio}. Sections~\ref{step:7} and~\ref{step:8} impose the pricing ceiling and quantify the effect of extending the horizon.

Doval and Skreta~\cite{design} give a general support bound for an attained constrained information design problem. With two states and one inequality their Corollary~3.1 gives at most three posteriors. Here a posterior is the local down probability and the constraint bounds the mean entropy from below. Our argument also places each atom in a specified interval and identifies where the unique optimum needs all three.

Fair-coin blocks can hide a lower entropy rate. For each \(k\ge1\), the two-faced Markov chains of Ryabko and Monarev~\cite{twoface} (Theorem~3 and its proof) and Ryabko~\cite{blocks} (Theorem~1(i),(iii)), started with a uniform \(k\)-block, have uniform \(k\)-blocks at every position and entropy rate \(h(p)\) for \(0<p<1\). Corollary~\ref{cor:hide} allows every \(0<q<1\) and \(0\le H\le h(q)\), including zero. For \(q\le d\) and \(H<h(q)\), it bounds guaranteed power by the level at every horizon.

Here is the zero-entropy example for three moves. Take \(a=2,b=1/2\), hence \(d=2/3\). Start the repeating word \(00010111\) at a uniformly chosen cyclic position. Its three-bit windows, including those crossing the boundary, are
\[
 000,\quad001,\quad010,\quad101,\quad011,\quad111,\quad110,\quad100.
\]
Each appears once. Thus the window has exactly the product law with parameter \(1/2\), which the power tilt realizes at \(\gamma=1/2\) since it halves the reference down odds. Yet the shift permutes the eight phases in one cycle, so the source is stationary ergodic. Its entire future is determined by the phase and its entropy rate is zero. Equation (4) gives rate \(\log 2\). The example fixes the source only for this three-move comparison. The hidden-rate corollary chooses a new source when the prescribed horizon changes.

Dybvig~\cite{dybvig} and the literature on payoff efficiency, pricing kernels and ambiguity~\cite{payoffs,pricing,ambiguity} concern the choice of portfolios and payoffs. Rejection here concerns a specified family of laws at a fixed horizon. It does not identify preferences.

\section{Data availability and use of AI}
The formalization covers 22 of 22 mathematical claims in the source, including 7 of 7 main claims. The numerical illustration, economic interpretation and literature comparisons lie outside that count. AI systems generated and checked the mathematics and prepared this paper. No human mathematician has yet refereed the proof.

\end{document}